\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,tabularx,array}
\usepackage[margin=2.7cm]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{problem}{Problem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{status}{Status}

\newcommand{\q}[1]{\guillemotleft\,#1\,\guillemotright}
\newcommand{\ts}[3]{\href{https://www.youtube.com/watch?v=#1&t=#2}{#3}}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Cat}{\mathbf{Cat}}
\newcommand{\own}{\textsuperscript{(e)}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title[The open problems of the Buffalo lectures]{The open problems of Grothendieck's 1973 Buffalo lectures,\\ and what became of them}
\author{Michel Hua}
\address{Independent researcher, Paris, France}
\email{michel@commutator.io}
\thanks{ORCID 0009-0002-8304-0683.}
\date{10 December 2026; revised 13 and 20 December 2026}

\begin{document}
\begin{abstract}
In the spring and summer of 1973 Grothendieck gave three courses at the State University of New York at Buffalo, on topos theory, on algebraic geometry and on group schemes, whose recordings are online. In them he asks some twenty questions he cannot answer, states conjectures, and hands problems to the audience. We list them from the recordings, with the second at which each is asked, and say what the literature has made of each. Most are settled. Several went against what he expected: his characterisation of presheaf topoi by two exactness properties of $\Set$, which sheaves on a chain satisfy without being a presheaf topos, the non-existence of a right adjoint $f^!$, the colimits of accessible categories, and the descent of immersions that are not quasi-compact. Quasi-coherent sheaves, of which he said it was not known whether they descend along universal effective epimorphisms, pull back fully faithfully along all of them, and descent itself can fail. Perrin proved his main conjecture on group schemes in 1976, and the effectivity of finite equivalence relations had been answered by Venken in 1971, two years before he raised it again at Buffalo. Some answers are ours; the longer proofs are given in companion articles. Answers to the points we had left open were announced in December 2026 and await a reader: on mixed large classes of limits and colimits in his \q{problem three}, on the accessibility of reflective subcategories, said to be equivalent to Vop\v{e}nka's principle, and on descent in ZFC, where our proof assumes the continuum hypothesis or a weaker axiom.
\end{abstract}
\maketitle
\enlargethispage{2pt}

\section{The lectures and the method}

The recordings are on a YouTube channel under the pseudonym \q{Erwin Schulhoff}: four videos for the topos course (April--July 1973), four for algebraic geometry (May--July) and two for group schemes (June--July), the last two also carrying some sessions of the algebraic geometry course. The edition has made an index of results for each course, with the second at which each statement is made, and reconstructed the blackboards. For this note we searched the transcripts for the places where he says that something is not known, that he cannot prove it, that he expects or suspects it, or where he calls it a conjecture or a problem; we kept the ones he frames as questions, and dropped asides and routine omissions. Each problem below gives the video and the time (a link to that second), how he frames it, and its status, with the references we checked. Where we give an argument of our own, not found in the literature, it is marked \own.

The transcripts are first passes from captions and Whisper that no one has checked, and a few exchanges with the room are hard to attribute. He also corrected himself: on 10 July he retracted several claims of 2 July on algebraic theories (the transitivity of strict cogeneration, a two-step construction, a criterion by strict cogenerators). We report the question as finally posed.

\section{Topoi}

Video 2 of the topos course is \texttt{PqCQM3Pcl6Q} unless stated.

\begin{problem}[\ts{PqCQM3Pcl6Q}{1h26m22s}{1:26:22} and \ts{PqCQM3Pcl6Q}{7h31m23s}{7:31:23}]\label{p:presheaf}
Are the presheaf topoi $\widehat C$ exactly the topoi that share all the exactness properties of $\Set$, including those involving infinite limits: arbitrary sums and products distributive, and arbitrary products of epimorphisms epimorphic?
\end{problem}
The two properties are the conditions he means, not examples: together, he says, they give a characterisation of the topoi $\widehat C$ and imply all the other exactness properties of $\Set$; he says \q{I suspect} and that it should not be too hard to prove (\ts{PqCQM3Pcl6Q}{1h24m13s}{1:24:13}--1:28:00). He returns to it once, at \ts{PqCQM3Pcl6Q}{7h31m49s}{7:31:49}--7:33:15: the topoi with these two properties are what he calls \q{essential topoi}, his own name, and he conjectures that they are the presheaf topoi, \q{at least when they have generators}, saying he is \q{pretty sure} of it without having found a proof. Checked in the transcript (captions and a Whisper pass), not by ear; the statement of (B) at 1:26:25--1:26:40 and the words \q{presheaf}, \q{pretty sure} and $\widehat C$ at 7:32:56--7:33:19 are not yet checked by ear.

\begin{status}
Read as (A) and (B) below, the two properties he names, false\own. Write (A) for \q{arbitrary products of epimorphisms are epimorphisms} and (B) for \q{arbitrary products distribute over arbitrary sums}. What the two conditions together characterise is not settled here. Lucyshyn-Wright's theorem \cite[1.5.5]{lw} says that a topos is totally distributive in the sense of Rosebrugh and Wood \cite{rw}, with a small dense generator, exactly when it is an essential subtopos of a presheaf topos; that (A) and (B) amount to total distributivity is neither in the lecture nor proved here. Condition (B) alone says that $E$ is locally connected (applied to sums of copies of the terminal object, (B) says that the constant-sheaf functor $\Set \to E$ preserves products, hence all limits, so that it has a left adjoint by the adjoint functor theorem; conversely, a locally connected topos is generated by connected objects, and maps from a connected object into either side of (B) are computed as in $\Set$), and the two conditions are independent: sheaves on the Cantor set satisfy (A) and not (B), sheaves on $\mathbf R$ satisfy (B) and not (A). A topos with both and not a presheaf topos is the topos of sheaves on $[0,1)$ whose open sets are the intervals $[0,a)$: its frame is the complete chain $[0,1]$, which is completely distributive, so (A) and (B) hold, but it has no nonzero projective object, while a presheaf topos is generated by its projective representables; the presheaf topoi are exactly the topoi with (B) and enough projectives, by Bunge's characterisation by indecomposable projective generators \cite{bunge}. In the localic case, $\mathrm{Sh}(L)$ satisfies (A) and (B) exactly when $L$ is completely distributive, and is a presheaf topos exactly when $L$ is join-generated by completely join-prime elements. His \q{essential topoi} are the topoi with (A) and (B), a name of his own, not the essential geometric morphisms of later usage, and that they are the presheaf topoi is stated as a conjecture. We do not claim that the facts above are new, only that we have not found them stated.
\end{status}

\begin{problem}[\ts{PqCQM3Pcl6Q}{4h5m50s}{4:05:50}]\label{p:fshriek}
For a morphism of topoi $f$, can $f_*$ have a right adjoint $f^!$ on sheaves of sets without $f$ being an equivalence?
\end{problem}
He has \q{a feeling} that it cannot, and concludes that the notation $f^!$ has no reason to exist for topoi.

\begin{status}
False, even for an open dense immersion, the case he was testing. For the open point $j$ of the Sierpi\'nski space $S$, whose sheaves are the maps $A\to B$ (sections over $S$, then over the open point), $j_*$ is the diagonal $A\mapsto(A\to A)$, which is the constant-sheaf functor of $S$, and its right adjoint is the global-sections functor $\Gamma$\own. More generally, for a small category $C$ with a terminal object the global-sections functor $\Gamma\colon \widehat C\to\Set$, the direct image of $\widehat C\to\Set$, has a right adjoint: $\widehat C$ is a local topos, and such morphisms are the local maps studied by Johnstone and Moerdijk \cite{jm}.
\end{status}

\begin{problem}[\ts{PqCQM3Pcl6Q}{5h18m59s}{5:18:59}]\label{p:classifying}
Every type of algebraic structure, in a broad sense, should have a classifying topos with a universal model, added axioms should correspond to subtopoi, and the homotopy type of the classifying topos should be a classifying space of the structure.
\end{problem}
He states it as a programme and says he has checked it on a dozen or two examples.

\begin{status}
Carried out for geometric theories: every geometric theory has a classifying topos with a generic model (Joyal--Reyes; Makkai--Reyes \cite{mr}; Hakim for rings and local rings \cite{hakim}), quotient theories correspond to subtopoi (Caramello \cite{caramello}), and for groups and categories the classifying topos has the weak homotopy type of the classifying space (Moerdijk \cite{moerdijk}). The restriction is that \q{structure} means geometric theory.
\end{status}

\begin{problem}[\ts{PqCQM3Pcl6Q}{8h38m47s}{8:38:47}, \ts{PqCQM3Pcl6Q}{8h46m26s}{8:46:26}]\label{p:exactness}
Can every exactness property be written as \q{every $D$-functor $I\to C$ factors through a given $D$-functor $I\to I'$}? Is \q{every semigroup object is a monoid} an exactness property?
\end{problem}
This comes from a discussion with the room after the session, and who says what is not always clear.

\begin{status}
Formalised by Jacqmin and Janelidze as exactness sequents of sketches, which cover what they call first-order exactness properties, among them properties of internal structures such as an internal monoid being a group, and not higher-order ones such as having enough projectives \cite{jacqmin}. \q{Every semigroup object is a monoid} holds only in the trivial category: the left-zero multiplication $X\times X\to X$ is associative, and a unit $e\colon 1\to X$ for it forces $\mathrm{id}_X=e\circ{!}$, so $X\cong 1$; since every object carries this multiplication, the category is trivial\own.
\end{status}

Two further questions are answered on the spot. Asked for a criterion characterising sober spaces (\ts{PqCQM3Pcl6Q}{1h55m37s}{1:55:37}), he says he knows none that can be read off the topos, since a space and its sobrification have the same sheaves; the intrinsic criteria are standard \cite{stone}. And the universal problem for torsors under a group $G$ of a topos $S$ (\texttt{ORG14LNb5gE}, \ts{ORG14LNb5gE}{3h15m58s}{3:15:58}) he solves at once with the topos of $G$-objects of $S$, as in Giraud \cite{giraud}.

\section{Algebraic theories relative to a class of limits}

For a class $D$ of limits and colimits, he considers the 2-category $\Cat_D$ of categories with $D$-limits and $D$-functors, and calls a theory algebraic if it is obtained from a set $I$ of base objects by stepwise rules: the free $D$-envelope, adjoining arrows, imposing axioms.

\begin{problem}[\ts{PqCQM3Pcl6Q}{8h34m57s}{8:34:57}]\label{p:representable}
Are the algebraic theories relative to $D$ exactly the theories $C\mapsto \operatorname{Hom}_D(R,C)$ 2-represented by objects $R$ of $\Cat_D$?
\end{problem}
\begin{status}
Settled: yes for small $R$, which is his own argument and the modern presentation of small categories with limits by generators and relations (sketches, essentially algebraic theories \cite[ch.~3]{ar}); no in general. For $D$ the small limits, $R=\Set$ is representable, with $\Set^{\mathrm{op}}$ as its category of models in $\Set$, which is not accessible, while stepwise theories have locally presentable categories of models; he gives this example himself on 10 July. For $D$ all small limits the algebraic $R$ are, up to duality, the opposites of locally presentable categories, the form Gabriel--Ulmer duality gives \cite{gu}.
\end{status}

\begin{problem}[\ts{PqCQM3Pcl6Q}{10h3m6s}{10:03:06}]\label{p:envelope}
For which $D$ are the envelope problem (the free $D$-completion of a category) and the localisation problem in $\Cat_D$ solvable? He knows them for finite limits and for topoi, and not for additive, abelian or Karoubian categories.
\end{problem}
\begin{status}
Settled for every small class $D$ by Kelly's transfinite constructions and two-dimensional monad theory \cite{kelly, bkp}, for mixed classes through the monadicity of chosen limits and colimits \cite{kl2000} and coproducts of 2-monads \cite{kl1997, lack}, as assembled in the companion article \cite{three}, with explicit answers: the idempotent completion for Karoubian categories, the biproduct completion of the free preadditive category for additive ones, the free abelian category of Freyd and Adelman \cite{freyd, adelman}, the exact completion of Carboni and Celia Magno \cite{ccm}. For a large class, such as all small limits, the answers depend on size, as he noted on 10 July: localisations of large categories need not be locally small.
\end{status}

\begin{problem}[\texttt{4gynb9uTEE4}, \ts{4gynb9uTEE4}{2h3m54s}{2:03:54} and \ts{4gynb9uTEE4}{2h10m23s}{2:10:23}]\label{p:three}
\q{Problem three}: is $I\to R$ basic if and only if every strictly full subcategory of $R$ stable under $D$-limits and containing the image of $I$ is $R$ itself? And, conjecturally, can $I$ be enlarged so that no arrows remain to be adjoined, only axioms?
\end{problem}
\begin{status}
Settled\own, except for mixed large classes $D$, where an answer has been announced; the proofs are in the companion article \cite{three}. Write (G) for the condition of the problem; it holds exactly when the transfinite closure of $I$ under $D$-limits and $D$-colimits exhausts $R$, after $\rho$ steps when the shapes of $D$ have fewer than $\rho$ arrows \cite[\S3.5]{kellybook}. Basic implies (G) for every $D$, with no assumption; assuming, as he does, that envelopes, localisations and the other constructions exist in $\Cat_D$, $I\to R$ is basic if and only if (G) holds and $R$ is algebraic over some base \cite{three}. For a small class $D$ every $R$ satisfying (G) is essentially small, hence algebraic, so the equivalence holds with the base fixed; it also holds for Grothendieck topoi. For $D$ all small limits it fails: every set is an equaliser of two maps between powers of $2$, so $\{2\}\to\Set$ satisfies (G) after two steps, but $\Set$ is not algebraic, since $2$ is not presentable in $\Set^{\mathrm{op}}$. The statements about sets are checked in Lean, with the standard axioms only (\texttt{Buffalo/\allowbreak CategoryTheory/\allowbreak ProblemThree.lean} in \url{https://github.com/Commutator-IO/GrothendieckArchivesProofs}): every set is in bijection with that equaliser, the saturation of $\{2\}$ under limits has every set at its second stage and no three-element set at its first, and $2$ is not $\kappa$-presentable in $\Set^{\mathrm{op}}$ for any regular $\kappa$; that $\Set$ is not algebraic, which uses Kelly's sketches, is not formalised. In an algebraic category the saturation stops after a small number of steps, so an example of Adámek and Rosický \cite[Example~6.38]{ar}, a colimit closure that needs a proper class of steps, gives a second counterexample, for all small colimits, and shows that the number of steps is not bounded in general \cite{three}. The second question has a positive answer in the locally presentable case by Gabriel--Ulmer: taking for $I$ the opposite of the $\lambda$-presentable objects, the category of models is the category of $\lambda$-continuous functors on $I$, so that only axioms remain to be imposed \cite{gu}. The converse for mixed large classes, such as finite limits with all colimits but no exactness condition, we left open. Alderliefste \cite{alderliefste04454}, in a paper produced by AI and checked by no human, by its own statement, announces that it fails there: for finite limits and all small colimits, $\Set^{\mathrm{op}}$ is generated by $\{2\}$ in two steps and is not algebraic, while the free category on one object is algebraic and no small family generates it in a small number of steps. We have not checked it. Two related statements of the course on topoi (\ts{ORG14LNb5gE}{1h51m23s}{1:51:23}, \ts{ORG14LNb5gE}{1h59m7s}{1:59:07}), that every object of a later stage is covered by images of earlier ones and that the finite products of a basic $I$ generate, are false as stated: adjoining an arrow $1\to1\sqcup1$ to $\Set$ gives $\Set\times\Set$, in which $(1,0)$ is not covered by the diagonal \cite{three}.
\end{status}

Around these he asks whether faithfulness of $\operatorname{Hom}_D(R,C)\to C^I$ for all $C$ suffices for algebraicity (\ts{PqCQM3Pcl6Q}{9h40m36s}{9:40:36}, \ts{PqCQM3Pcl6Q}{10h0m19s}{10:00:19}). It does not, as he reports himself later, citing an example he attributes to Isbell (the name is uncertain in the recording; \ts{4gynb9uTEE4}{2h3m54s}{2:03:54}). In the session itself he and the room arrive at lattices, and a large ordinal; $\Set$ with $I=\{2\}$ is another counterexample, faithfulness holding because every set is a limit of powers of $2$\own. His hope of a bound on the number of limit operations (\ts{PqCQM3Pcl6Q}{8h8m14s}{8:08:14}) he retracted himself on 10 July.

\section{Accessible categories}

\begin{problem}[\texttt{4gynb9uTEE4}, \ts{4gynb9uTEE4}{1h31m3s}{1:31:03}]\label{p:colim}
Is a small 2-colimit in $\Cat$ of accessible categories accessible?
\end{problem}
\begin{status}
No in general\own. Let $B$ be the free category on arrows $a\colon u\to v$, $b\colon v\to w$, $h\colon u\to w$, map it to the chain $0<1<2$ and to the free monoid on one generator $t$, sending $a,b,h$ to $t$. The pushout, strict or pseudo, is the one-object category with endomorphisms $\{1,t\}$ and $t=t^2$, since $h=ba$ in the chain; the idempotent $t$ does not split, while accessible categories split idempotents. The three categories are small and idempotent-complete, hence accessible, and the functors are accessible. He expected the answer yes, while noting that a sum of two categories with colimits has none. Directed colimits of accessible categories along accessible full embeddings are accessible (Paré--Rosický \cite{pr}). The limit side, which he recalls from SGA~4, is right in modern form \cite[ch.~5]{mp}.
\end{status}

\begin{problem}[\texttt{4gynb9uTEE4}, \ts{4gynb9uTEE4}{1h51m31s}{1:51:31}]\label{p:reflective}
Is a full subcategory of an accessible category, stable under limits and with a left adjoint inclusion, accessible?
\end{problem}
\begin{status}
Yes under an extra hypothesis; in ZFC alone we have not found it settled. When the inclusion is also accessible, the condition he proposed adding, and the ambient category is locally presentable, the answer is yes in ZFC \cite[2.78]{ar}. Under Vop\v{e}nka's principle the answer is yes for a locally presentable ambient category \cite[ch.~6]{ar}. Under the weak Vop\v{e}nka principle every limit-closed full subcategory of a locally presentable category is reflective, and this fails in the category of graphs when the weak principle fails \cite{art}, \cite[6.22]{ar}; Wilson showed that the weak principle does not imply the full one \cite{wilson}. A reflective, limit-closed, non-accessible subcategory in a model of the weak principle without the full one would show that ZFC does not decide the question; we have not found one in print. Alderliefste \cite{alderliefste04462}, in a paper produced by AI and checked by no human, by its own statement, announces that the question is equivalent to Vop\v{e}nka's principle: every reflective full subcategory of an accessible category is accessible if and only if the principle holds, and abelian groups as ambient category are enough. ZFC alone would then not prove the answer he asks about. We have not checked it.
\end{status}

\begin{problem}[\texttt{4gynb9uTEE4}, \ts{4gynb9uTEE4}{4h48m17s}{4:48:17}]\label{p:dual}
If $E$ and $E^{\mathrm{op}}$ are both accessible, is $E$ equivalent to the point?
\end{problem}
\begin{status}
No: the two-element chain is a counterexample, being, like its opposite, small and idempotent-complete. With small colimits in $E$, as he assumes for his main theorem, $E$ and $E^{\mathrm{op}}$ are both locally presentable, and then $E$ is a preorder, hence a complete lattice (Gabriel--Ulmer \cite[Satz~7.13]{gu}).
\end{status}

\section{Algebraic geometry and group schemes}

\begin{problem}[\texttt{vuys5SNs2eQ}, \ts{vuys5SNs2eQ}{3h31m11s}{3:31:11}; see also \ts{vuys5SNs2eQ}{2h59m31s}{2:59:31}]\label{p:immersion}
Do immersions that are not quasi-compact descend along a faithfully flat quasi-compact morphism? At 2:59:31: is descent of subschemes exact without retrocompactness? (\q{you asked for an open problem}).
\end{problem}
He believes the first but cannot prove it; his attempt by a filtered union of quasi-compact opens fails on his own example, the closed points of the line.

\begin{status}
Both are false. Open, closed and quasi-compact immersions descend along fpqc coverings, and immersions along fppf ones \cite[02L3, 02L6, 02L8, 02YM]{stacks}; on the underlying sets, locally closed and retrocompact subsets descend along fpqc morphisms, and locally closed ones along fppf morphisms \cite[Thms~4.1, 4.2]{rydh}. The disjoint union of the $\operatorname{Spec}\mathbf F_p$ mapped to $\operatorname{Spec}\mathbf Z$ is not an immersion, but becomes one after the faithfully flat base change $\operatorname{Spec}\prod_p\mathbf Z_{(p)}\to\operatorname{Spec}\mathbf Z$; the same subscheme answers the second question. The example, base change included ($\prod_q\mathbf Z_{(q)}/p\cong\mathbf F_p$), is in a comment of August 2026 on Stacks tag 02YL, which we checked; it is not refereed, and we found no earlier published counterexample. The subscheme is the one he used in class, the closed points, taken after base change.
\end{status}

\begin{problem}[\texttt{3ULFIl\_2Wis}, \ts{3ULFIl_2Wis}{5h4m48s}{5:04:48}]\label{p:perrin}
\q{The main conjecture}: a connected separable group scheme over a field is an extension of a group of finite type by an affine group, the quotient map faithfully flat and quasi-compact; equivalently a filtered limit of groups of finite type with affine transition maps.
\end{problem}
\begin{status}
Proved by Perrin \cite{perrin}, a summary of his Orsay work: every quasi-compact group scheme over a field is a filtered limit of algebraic quotients with affine kernels, with transition maps affine from some index on; he notes that the statement had been conjectured in EGA~IV. A connected group scheme over a field is quasi-compact, as Grothendieck recalls just after the statement. Perrin's counterexample with abelian varieties of growing dimension is the phenomenon Grothendieck wanted to exclude at \ts{3ULFIl_2Wis}{5h11m21s}{5:11:21}, the dimensions of the abelian quotients being bounded.
\end{status}

Asked for a characterisation of schemes among algebraic spaces (\ts{3ULFIl_2Wis}{6h39m12s}{6:39:12}, a session of the algebraic geometry course recorded on this video), he answers that it would solve the representability problem, and no; there are sufficient criteria and partial results \cite[03XX, 0ADD, 03JI, 0D2W]{stacks}. Smaller questions are settled. In the algebraic geometry course: whether a Noetherian spectrum, the ascending chain condition on radical ideals, is the same as the ascending chain condition on primes (\texttt{51wmmpHand0}, \ts{51wmmpHand0}{7h42m27s}{7:42:27}; no: an infinite product of fields has only maximal primes and an infinite, non-Noetherian spectrum\own; see Ohm and Pendleton for rings with Noetherian spectrum \cite{ohm}); and whether a scheme can have no closed point (\texttt{Oqhr-Gt66es}, \ts{Oqhr-Gt66es}{0h10m49s}{0:10:49}; yes \cite[01IY]{stacks}). There he also states that the local schemes are those with a unique closed point. That holds for quasi-compact schemes, but not in general: $W\sqcup\operatorname{Spec}k$, with $W$ a scheme without closed point, has a unique closed point and is not local\own. In the group-schemes course: whether a monoid scheme with a closed unit section is separated (\texttt{3ULFIl\_2Wis}, \ts{3ULFIl_2Wis}{3h56m26s}{3:56:26}; no: adjoin a unit, as an extra rational point, to a non-separated scheme with a rational point $c$ and the constant multiplication $xy=c$\own). 

\begin{problem}[\texttt{3ULFIl\_2Wis}, \ts{3ULFIl_2Wis}{6h26m20s}{6:26:20}--\ts{3ULFIl_2Wis}{6h27m24s}{6:27:24}]\label{p:qcoh}
Along a morphism of universal one-descent, that is a universal effective epimorphism of schemes, do quasi-coherent sheaves descend? Is pulling them back at least fully faithful?
\end{problem}
A listener asks why the topology is not defined by all such morphisms; he answers that it would be the finest one for which representable functors are sheaves, but that these morphisms are hard to handle, and that one does not know whether quasi-coherent sheaves descend along them, or whether pulling back is even faithful. He adds that this may be provable; the doubt he voices next concerns other properties of faithfully flat quasi-compact morphisms, not this one (checked by ear on the recording, 6:27:40--6:28:15, by Michel Hua on 13 December 2026). This is an algebraic geometry session recorded on the group-schemes video.

\begin{status}
Mostly settled\own; the proofs are in a companion article \cite{qcoh}. Pulling back quasi-coherent sheaves along any universal effective epimorphism is fully faithful, with no quasi-compactness: test against the square-zero extension $\mathcal O_Y\oplus F$ and the affine line. Along a quasi-compact one, descent is effective; this is due to Mesablishvili \cite{mesablishvili2004,mesablishvili-acs}, and the companion article gives an independent proof through a finite affine cover, which reduces to the affine case, where universal effective epimorphisms are the pure ring maps and descent holds exactly along pure maps \cite[0EUA, 08XA]{stacks}, \cite{mesablishvili}. Without quasi-compactness, effectivity can fail: if some nonprincipal ultrafilter $U$ on the primes is generated by $\aleph_1$ sets, for instance under the continuum hypothesis, the family $\{\operatorname{Spec}\mathbf Z_A\to\operatorname{Spec}\mathbf Z\}_{A\in U}$ of the Stacks Project \cite[0EUG]{stacks} is a universal effective epimorphism along which some descent datum, an extension of $\mathcal O$ by $\bigoplus_p\mathbf Z/p$, is not effective; the obstruction is a clopen set of $\beta\mathbf N\setminus\mathbf N$ minus the point $U$ that does not extend, which exists at points of character $\aleph_1$ by the butterfly lemma of Fine and Gillman \cite[Lemma~3.1]{pitz}. In the model of van Douwen, Kunen and van Mill the obstruction used here vanishes, so ultrafilters do not settle the question in ZFC. Replacing the ultrafilter by a filter does, according to two announcements of December 2026: He's, by a Hausdorff gap \cite{he}, and Alderliefste's \cite{alderliefste04455}, in a paper produced by AI and checked by no human, by its own statement, which arranges the primes in infinitely many infinite columns; the latter also announces that after adding $\aleph_2$ Cohen reals descent is effective along every free ultrafilter. For the column filter we have proved in Lean that the descent datum is not effective and that every $\mathbf Z$-module is the equaliser of its localisations (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/AlgebraicGeometry/Alderliefste2612_04455Descent.lean}{\texttt{Alderliefste2612\_04455\allowbreak Descent.lean}} and \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/AlgebraicGeometry/Alderliefste2612_04455Equalizer.lean}{\texttt{Equalizer.lean}}); the passage from there to a universal effective epimorphism of schemes is not formalised. The affine core of full faithfulness is checked in Lean, with the standard axioms only (\texttt{Buffalo/\allowbreak AlgebraicGeometry/\allowbreak QcohDescent.lean} in \url{https://github.com/Commutator-IO/GrothendieckArchivesProofs}): if $N\to B\otimes_AN\rightrightarrows B\otimes_AB\otimes_AN$ is an equaliser, base change $\operatorname{Hom}_A(M,N)\to\operatorname{Hom}_{\mathrm{Des}}(B\otimes_AM,\,B\otimes_AN)$ is bijective for every $A$-module $M$; conversely, bijectivity for $M=A$ gives the equaliser condition for $N$, and that condition for all modules is equivalent to $A\to B$ being pure \cite[08WE]{stacks}. The step from universal effective epimorphisms to the equaliser condition, effectivity, and the non-affine case are not formalised.
\end{status}

\section{Effectivity}\label{sec:eff}

At the end of the algebraic geometry session of 11 July, recorded on the second group-schemes video (\texttt{3ULFIl\_2Wis}, \ts{3ULFIl_2Wis}{6h59m50s}{6:59:50}), asked for open problems, he gives the effectivity of finite equivalence relations on a finite scheme over a field, posed in FGA in 1961, and says he suspects a negative answer. It had been answered negatively, over every field, by Venken in 1971: Corollary~3.1 of a note on the descent of flat modules gives a non-effective equivalence relation on the spectrum of a local Artin algebra of dimension $33$ \cite{venken}. A companion note checks that example by machine and gives a second one, of length $15$ ($16$ in characteristic~$2$), by restricting Raicu's relation on the plane \cite{effective}. Examples of length $12$ have been given by Alderliefste \cite{alderliefste04453}, in a paper produced by AI and checked by no human; one from its working version is proved non-effective in Lean.

\section{Summary}

The column Lean says which questions are stated as propositions, none of these propositions being proved (parts of several questions are, see below), in \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/OpenProblems/Buffalo.lean}{\texttt{OpenProblems/\allowbreak Buffalo.lean}} (the descent of quasi-coherent sheaves in \texttt{BuffaloQcoh.lean}); where the answer is negative, the proposition is the positive statement asked, which he expected except for effectivity, and it is false. For problem three, \lean{ProblemThree} assumes the existence of the constructions, which is not known for all small limits, so it is not refuted there; the question without (H) is \lean{Problem\allowbreak Three\allowbreak Unconditional}, refuted for all small limits modulo the statement that $\Set$ is not algebraic (\lean{Set\allowbreak Is\allowbreak Not\allowbreak Algebraic}). The notions the statements need and the libraries lack are defined in the companion files: the 2-category $\Cat_D$, algebraic theories, envelopes and localisations relative to $D$, and ``basic'' and ``algebraic'' relative to $D$ in \texttt{RelativeLimits.lean}; extensions and approximations of group schemes, through the quotient map and its kernel, in \texttt{GroupScheme\allowbreak Approximation.lean}; factorisation conditions in the sense of Jacqmin and Janelidze in \texttt{Exactness\allowbreak Sequents.lean}. Parts are proved. The first two points of the programme on classifying topoi are theorems for geometric theories, from the library of classifying topoi of \href{https://github.com/LeanPool/lean-pool}{lean-pool}: every geometric theory has a classifying topos with a universal model, and added axioms correspond to subtopoi (\texttt{ClassifyingTopoi.lean}); its third point cannot be stated, since no library defines the homotopy type of a topos, and \texttt{Classifying\allowbreak SpaceNerve.lean} only records the space side, $|N C|$ with $C$ as the homotopy category of $N C$. For exactness properties, the reading of the question over all properties is refuted (every factorisation condition holds in the trivial category), and the question is stated property by property, proved for the existence of a terminal object; that every semigroup object is a monoid only in the trivial category is proved in \texttt{Semigroup\allowbreak Objects.lean}, with units on one side only. For problem three, \texttt{ProblemThree.lean} proves the concrete halves of the counterexample $\{2\}\to\Set$ for all small limits. For the descent of quasi-coherent sheaves, \texttt{QcohDescent.lean} proves the affine core of full faithfulness.

\begin{table}[ht]
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{2.6cm}Y>{\raggedright\arraybackslash}p{3.3cm}@{}}
\toprule
Problem & His stance & Status & Lean \\
\midrule
\ref{p:presheaf} presheaf topoi & suspects yes & read as (A)+(B), the two properties he names, false: sheaves on the chain $[0,1)$\own & stated: \lean{Presheaf\allowbreak Topos\allowbreak Conjecture} \\
\ref{p:fshriek} $f^!$ & feels no & false; local morphisms \cite{jm} & stated: \lean{Pushforward\allowbreak With\allowbreak Right\allowbreak Adjoint\allowbreak Is\allowbreak Equivalence} \\
\ref{p:classifying} classifying topoi & programme & done for geometric theories & first two points proved for geometric theories: \lean{Classifying\allowbreak Topoi.lean}; third point not stateable \\
\ref{p:exactness} exactness properties & open in discussion & formalised \cite{jacqmin}; semigroup case trivial\own & stated, with the general reading refuted: \lean{Exactness\allowbreak Properties\allowbreak Are\allowbreak Factorisation\allowbreak Conditions}; semigroup case proved: \lean{Semigroup\allowbreak Objects.lean} \\
\ref{p:representable} algebraic $=$ representable & aim & yes for small $R$, no in general & stated: \lean{Algebraic\allowbreak Theories\allowbreak Are\allowbreak Representable} \\
\ref{p:envelope} envelopes, localisations & known in two cases & small $D$: yes \cite{kelly,bkp} & stated: \lean{Envelopes\allowbreak And\allowbreak Localisations\allowbreak Exist} \\
\ref{p:three} problem three & neither direction proved & $\Rightarrow$ yes; $\Leftrightarrow$ for small $D$; fails for all limits\own; failure for finite limits and all colimits announced \cite{alderliefste04454} & stated: \lean{Problem\allowbreak Three\allowbreak Unconditional}; refuted for limits modulo \lean{Set\allowbreak Is\allowbreak Not\allowbreak Algebraic}; basic $\Rightarrow$ (G) proved \\
\ref{p:colim} colimits of accessible & expects yes & no\own; directed, full embeddings: yes \cite{pr} & stated, special case: \lean{Colimit\allowbreak Of\allowbreak Small\allowbreak Accessible\allowbreak Is\allowbreak Accessible} \\
\ref{p:reflective} reflective subcategories & asks for a counterexample & yes if the inclusion is accessible and the ambient category locally presentable, or under Vop\v{e}nka \cite{ar}; equivalence with Vop\v{e}nka announced \cite{alderliefste04462} & stated: \lean{Reflective\allowbreak Limit\allowbreak Closed\allowbreak Is\allowbreak Accessible} \\
\ref{p:dual} $E$, $E^{\mathrm{op}}$ accessible & guesses the point & no: the two-element chain \cite{gu} & stated: \lean{Accessible\allowbreak Self\allowbreak Dual\allowbreak Is\allowbreak Point} \\
\ref{p:immersion} descent of immersions & believes yes & no (Stacks comment, 2026) & stated (first question): \lean{Immersion\allowbreak Descends\allowbreak Fpqc} \\
\ref{p:perrin} structure of group schemes & main conjecture & Perrin 1976 \cite{perrin} & stated: \lean{Perrin\allowbreak Extension}, \lean{Perrin\allowbreak Approximation} \\
\ref{p:qcoh} descent of quasi-coherent sheaves & not known & fully faithful; effective if quasi-compact; can fail under CH\own; failure in ZFC announced \cite{he,alderliefste04455} & stated: \lean{Qcoh\allowbreak Descent\allowbreak Effective} and two others; affine core proved: \lean{Qcoh\allowbreak Descent.lean} \\
\S\ref{sec:eff} effectivity & suspects no & no, over every field (Venken 1971) \cite{venken,effective} & stated: \lean{Finite\allowbreak Equivalence\allowbreak Relations\allowbreak Effective} \\
\bottomrule
\end{tabularx}
\end{table}

The answers announced in December 2026 remain to be checked: the converse of problem three for mixed large classes $D$ (Problem~\ref{p:three}), the status in ZFC alone of Problem~\ref{p:reflective}, and the descent of quasi-coherent sheaves in ZFC (Problem~\ref{p:qcoh}). Five of his expectations turned out wrong (Problems~\ref{p:presheaf} read as (A)+(B), \ref{p:fshriek}, \ref{p:colim}, \ref{p:dual} and~\ref{p:immersion}), and what he called unknown in Problem~\ref{p:qcoh} is mostly settled; his programme of classifying topoi, his main conjecture and his doubt about effectivity were borne out.

\subsection*{Use of language models}
The questions were located in the transcripts, and the literature searched, with language models (Claude Opus~5.5, Anthropic), which also wrote a first draft of this text and the arguments marked \own, under the author's direction. The transcripts start from YouTube's automatic captions and, for the one video that has none, from a transcription by a speech-recognition model (Whisper large-v3, OpenAI). The references were opened on their pages; the arguments marked \own\ have not been checked by a specialist.

\end{document}